\documentclass[11pt]{article}
\usepackage{qrs-paper}
\newtheorem{theorem}{Theorem}
\usepackage{tikz}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{angbracketleftbig}{27E8}
  \pdfglyphtounicode{angbracketrightbig}{27E9}
  \pdfglyphtounicode{vextendsingle}{007C}
\fi
\hypersetup{pdftitle={Low-temperature order in one-dimensional spin glasses with power-law interactions},
            pdfsubject={Long-range Ising spin glasses and formal verification in Lean 4},
            pdfkeywords={spin glass, long-range interactions, site overlap, Gibbs states, Lean 4},
            pdfauthor={CHAN TIN PING},
            bookmarksopen=true,bookmarksnumbered=true}
\allowdisplaybreaks[2]
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\ang}[1]{\left\langle #1\right\rangle}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\spn}{\{-1,1\}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\question}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\sample}{\mathcal E_{\sigma}(\beta)}

\title{Low-temperature order in one-dimensional spin glasses\\with power-law interactions}
\author{CHAN TIN PING\thanks{In response to an open-ended prompt from CHAN TIN PING, ChatGPT and Codex (OpenAI) developed the mathematical arguments and proofs, performed computational checks, formalized the results in Lean 4, and wrote and revised the manuscript.}}
\date{}

\begin{document}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\@title\par}\vskip .75em
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}\par}
\makeatother
\maketitle
\vspace{-.65em}
\begin{abstract}
In an Ising chain with independent centered Gaussian couplings of standard deviation
$r^{-\sigma}$ at distance $r$, $1/2<\sigma<1$, the mean squared site
overlap tends to one as temperature tends to zero, uniformly in chain
length. On the infinite line at low temperature, weak uniqueness fails.
For almost every realization of the couplings, a fixed plus exterior
yields two distinct Gibbs states related by spin reversal along
subsequences that may depend on the realization. We extend the overlap result to centered i.i.d.
bond variables of finite positive variance in a joint limit and to the
hierarchical Edwards--Anderson model. We answer Panchenko's question on positivity for a single
linear Gaussian field and use the result in a multiscale partition.
The results are formalized in Lean 4.
\end{abstract}

\section{What persists in a long chain?}\label{sec:overview}

Pairs of spins can have conflicting preferences for equal or opposite
signs. Draw two equilibrium configurations $s,t$ independently with the
same couplings. Do we see the same pattern twice? The \emph{overlap} $q$
averages $q_i=s_i t_i\in\{-1,+1\}$ over sites. In zero field a global flip
costs no energy. Choosing the better of $t$ and $-t$ leaves a fraction
$(1-|q|)/2$ of sites mismatched with $s$.

\question{Can we choose the temperature before knowing the length?}
In a finite Gaussian chain the ground state is almost surely unique up
to reversal. Patterns unrelated by reversal differ on a pair product, so
their energy difference is a nondegenerate Gaussian. The gap may shrink
with length. Yet for any tolerance, Theorem~\ref{th:order} gives one positive
temperature keeping the mean mismatch fraction below it at every length
$L$ on segments and cycles. We average over couplings and both draws.
At high temperature in zero field the mean squared overlap is $O(1/L)$.

\question{Can the origin feel a distant boundary?}
At low temperature we can choose growing intervals in advance so that
flipping the exterior from all $+1$ to all $-1$ changes the mean spin
at the origin by an amount bounded away from zero in mean square
(Theorem~\ref{th:weak}). Keep the exterior at $+1$. For symmetric disorder,
this mean almost surely has positive limsup and negative liminf along
these intervals
(Theorem~\ref{th:subseq}).

\question{How far does the result extend?}
Take couplings $r^{-\sigma}X$ with i.i.d. copies of a centered variable
$X$ of finite positive variance. Weak uniqueness still fails at low
temperature. The mean squared overlap tends to one as $L\to\infty$ and
temperature tends to zero jointly. For atomless laws the low-temperature
limit is uniform in $L$ (Theorem~\ref{th:finite}).
Corollary~\ref{cor:hea} proves order in the unperturbed hierarchical model.

\question{What drives the proof?}
Tilt any distribution on the unit ball by a linear Gaussian field.
For two independent draws given the field, the expected negative part
of their inner product vanishes as the field grows stronger, uniformly in
dimension and prior (Theorem~\ref{th:positivity}). This limits cancellation between block overlaps.

\newpage
\subsection*{How local agreement can disappear}

Let $q_A$ be the average of $q_i$ over a block $A$. Split the chain
into equal halves $A,B$. The samples $s,t$ may agree on $A$ while
$s,-t$ agree on $B$. No single choice of sign works for both halves.

\begin{center}
\begin{tikzpicture}[x=1bp,y=1bp,font=\sffamily\small]
  \definecolor{agree}{HTML}{006761}
  \definecolor{reverse}{HTML}{AA4019}
  \definecolor{ink}{HTML}{243E53}
  \fill[agree!7,rounded corners=3bp] (48,0) rectangle (191,60);
  \fill[reverse!7,rounded corners=3bp] (199,0) rectangle (342,60);
  \node[agree] at (119.5,72) {Same spins $\ (q_A=1)$};
  \node[reverse] at (270.5,72) {Opposite spins $\ (q_B=-1)$};
  \foreach \y/\val in {49/s_i,31/t_i,10/q_i} \node[ink] at (27,\y) {$\val$};
  \foreach \i/\s/\t in {0/+/+,1/-/-,2/-/-,3/+/+,4/-/-,5/+/+,6/+/-,7/-/+,8/+/-,9/+/-,10/-/+,11/-/+}{
    \pgfmathsetmacro{\xx}{62+23*\i+13*(\i>5)}
    \node[ink] at (\xx,49) {$\s$};
    \node[ink] at (\xx,31) {$\t$};
    \ifnum\i<6 \node[agree] at (\xx,10) {$+1$};
    \else \node[reverse] at (\xx,10) {$-1$};\fi
  }
  \draw[agree!40] (55,21)--(184,21);
  \draw[reverse!40] (206,21)--(335,21);
  \node[ink] at (383,10) {$q=0$};
  \draw[->,ink] (346,10)--(361,10);
\end{tikzpicture}
\end{center}
\nopagebreak
\noindent{\small\textbf{Figure 1.} Both halves have absolute overlap one.
Combining them loses the entire overlap.}\par

At a single site $|q_i|=1$ automatically. As we join blocks, the only
way to lose absolute overlap is cancellation between opposite signs.
For a pair $A,B$ the quantity $(q_Aq_B)_-=\max\{-q_Aq_B,0\}$ detects
exactly this conflict and gives it little weight if either overlap is
small. How can random couplings of both signs suppress it?

\head{The key identity for two blocks}
Record a configuration by the products of spins across the two blocks.
The resulting unit vector $u(s)$ satisfies
\[
 u(s)=\frac{(s_i s_j)_{i\in A,j\in B}}{\sqrt{|A||B|}},
 \qquad
 \boxed{\displaystyle u(s)\cdot u(t)
 =\frac{\sum_{i\in A}\sum_{j\in B}q_iq_j}{|A||B|}=q_Aq_B.}
\]
In Figure~1 the vectors point in exactly opposite directions.
The same products $s_i s_j$ occur in the interaction energy. Thus the
bonds between $A$ and $B$ provide a random linear field acting on
\emph{the very vectors whose inner product measures cancellation}.

\head{Why one field suffices}
In an interval of $N$ sites the variance of each crossing bond is at
least $N^{-2\sigma}$. We can generate each bond as the sum of two
independent Gaussians, one with this variance and one with the remaining
variance. Freeze the remainders and all other bonds. The first components
supply a single random factor in the weight of $s$,
\[
             \exp\{vG\cdot u(s)\},\qquad
             v=\beta N^{-\sigma}\sqrt{|A||B|},
\]
where $\beta$ is inverse temperature and $G$ is a standard Gaussian vector.
Both samples see the same $G$. For example, if the only choices were
two equally weighted opposite vectors, one sign of $G\cdot u$ would favor
one choice and the other sign would favor its opposite. At large $v$
the two draws would usually take the same choice.

The difficulty is that the number of choices can grow with $N$.
We only need to suppress \emph{negative} inner products. We can allow
orthogonal vectors. Theorem~\ref{th:positivity} shows that as $v$ grows, the expected
negative part of their inner product goes to zero, uniformly over the
dimension and all the weights held fixed.

For two blocks of size proportional to $N$, the strength grows like
$\beta N^{1-\sigma}$. This explains the role of $\sigma<1$.
The remaining difficulty is to sum the losses from single sites to
the entire chain.

\newpage
\subsection*{How to add the losses over all scales}

If $I$ has children $A$ with weights $w_A=|A|/|I|$, define the loss by
\[
 \ell_I=\sum_A w_A|q_A|-\Big|\sum_A w_Aq_A\Big|.
\]
It is one in Figure~1 and zero when all children have the same sign.
Pei \cite[Lemma~12.12 and pp.~151--152]{Pei} gives the binary telescoping
identity and the vector representation of a product of overlaps in the
hierarchical model.

\head{Why repeated halving is too expensive}
Our bound on the mean of $(q_Aq_B)_-$ is
$D(v)=O(\log\log v/\log v)$ as $v\to\infty$. Converting it to a bound
on the loss of absolute overlap costs a square root. At binary scales
$N=2^j$ and fixed $\beta$, our resulting upper bounds decay only as
$\sqrt{\log j/j}$. Their sum diverges. Even a very small error at each
merge would then give us no useful estimate for arbitrarily long chains.

\head{Fewer scales, more children}
Instead split a parent of size $N$ into about $N^\delta$ children, where
$\delta=(1-\sigma)/2$. Each has size about $N^{1-\delta}$. Two features
make this choice work together. The field strength for a pair of children
still grows like $\beta N^{1-\delta-\sigma}=\beta N^\delta$.
Moving up the tree, $\log N$ now grows geometrically, so the upper bounds
are summable. But there are many more pairs to control.

\begin{center}
\begin{tikzpicture}[x=1bp,y=1bp,font=\sffamily\small]
  \definecolor{blockA}{HTML}{006761}
  \definecolor{blockB}{HTML}{AC451C}
  \definecolor{other}{HTML}{455969}
  \draw[other!70] (5,78) -- (5,83) -- (419,83) -- (419,78);
  \node[other] at (212,94) {One interval of $N$ sites};
  \foreach \k/\col in {0/other,1/blockA,2/other,3/other,4/blockB,5/other} {
    \fill[\col!10,rounded corners=2bp] (6+70*\k,17) rectangle (68+70*\k,36);
    \foreach \i in {0,...,3} \fill[\col] (16+70*\k+14*\i,26.5) circle[radius=2.45bp];
  }
  \node[blockA,font=\sffamily\small\bfseries] at (107,6) {Block $A$};
  \node[blockB,font=\sffamily\small\bfseries] at (317,6) {Block $B$};
  \foreach \i in {0,...,3} {
    \foreach \j in {0,...,3} {
      \pgfmathsetmacro{\htop}{50+(3-\i+\j)*4.7}
      \draw[blockA!85,line width=.5bp] (86+14*\i,29.7)
        .. controls (107+14*\i,\htop) and (275+14*\j,\htop) .. (296+14*\j,29.7);
    }
  }
\end{tikzpicture}
\end{center}
\nopagebreak
\noindent{\small\textbf{Figure 2.} Each arc contributes one coordinate of
$u(s)$. For each pair of children we expose just its crossing bonds,
leaving the distribution of the whole system unchanged.}\par

\head{Why the number of pairs does not hurt}
Choose two children independently, each with probability proportional
to its size. The squared loss at a merge is bounded by twice the
\emph{average} of $(q_Aq_B)_-$ over these choices
(see \eqref{eq:loss}). The weights of the pairs add to one. We can
therefore use the single-pair estimate separately for each pair, with
no factor counting the pairs. Follow a uniformly chosen site up to the
root. Averaged over the site, the losses on its path add up to exactly
$1-|q|$, since the initial absolute overlap is one.

\head{Why the same proof detects a boundary}
With free ends and no field, each mean spin vanishes. Fix all exterior
spins to $+1$ and pair the interval of length $L$ with the next $L$ sites
to its right. This exterior block has overlap one. The pair estimate
then controls $q_-$ with field strength $\beta 2^{-\sigma}L^{1-\sigma}$.
Averaging independent draws at fixed couplings gives
$\langle q\rangle=L^{-1}\sum_i\langle s_i\rangle^2$.
Since $q=|q|-2q_-$, the average of $\langle s_i\rangle^2$ over sites and
disorder is close to one at low temperature. Section~\ref{sec:weak}
detects this effect at the origin.

\head{Where to enter the proof}
For the spin glass, read Section~\ref{sec:statements},
Theorem~\ref{th:positivity} and Sections~\ref{sec:chain}--\ref{sec:weak}.
Sections~\ref{sec:pair}--\ref{sec:local} prove the Gaussian estimate.

\newpage
\section{The model and the two tests for order}\label{sec:statements}

\head{The finite chain}
Fix $1/2<\sigma<1$. The lower endpoint ensures that the total variance
of the interactions at one site stays bounded as the chain grows,
since $\sum_{r\ge1}r^{-2\sigma}<\infty$.
On $V_L=\{1,\ldots,L\}$ use either $d(i,j)=|i-j|$ or the cycle distance
$\min\{|i-j|,L-|i-j|\}$. Let $g_{ij}$ for $i<j$ be independent standard normal
variables. At temperature $T>0$ put $\beta=1/T$ and write
\begin{equation}\label{eq:ising}
  \mu(s)\ \propto\ W(s)\exp\left(\beta\sum_{i<j}d(i,j)^{-\sigma}g_{ij}s_i s_j\right),
  \qquad s\in\spn^{V_L}.
\end{equation}
The zero-field model has $W=1$. We allow any finite nonnegative weight
$W$, not identically zero, independent of the internal couplings. This
includes the effect of fixed exterior spins through their bonds to the
interval. Draw two replicas $s,t$ independently from $\mu$ at fixed
disorder. Put $q_i=s_it_i$, $q_A=|A|^{-1}\sum_{i\in A}q_i$ and $q=q_{V_L}$.
Brackets denote Gibbs averages and $\E$ averages all disorder, including $W$.

\begin{theorem}[Site overlap]\label{th:order}
For every $1/2<\sigma<1$, both distances and all such weights,
\begin{equation}\label{eq:main}
 \lim_{\beta\to\infty}\inf_{L,W}\E\ang{|q|}
   =\lim_{\beta\to\infty}\inf_{L,W}\E\ang{q^2}=1.
\end{equation}
For $W=1$ and every sufficiently small fixed $\beta>0$, $\E\ang{q^2}=O_\sigma(L^{-1})$.
\end{theorem}

Conditional independence of the replicas gives, for every such $W$,
\[
 \E\ang{q^2}=\frac{1}{L^2}\sum_{i,j}\E\ang{s_i s_j}^2 .
\]
For $W=1$ the one-site means vanish, so the terms are squared covariances
averaged over disorder. The sum divided by $L$ is the spin-glass susceptibility.
A positive lower bound on $\E\ang{q^2}$ then detects correlations at
macroscopic distances, since pairs at distance $o(L)$ contribute only $o(1)$.

\head{A fixed observation site}
On the infinite line, keep the spins outside a finite interval fixed
at $+1$ or all at $-1$. Write $\ang{\cdot}_{I,+}$ and
$\ang{\cdot}_{I,-}$ for the two Gibbs averages. We choose the growing
intervals before seeing any couplings.
If the exterior loses its influence as the endpoints recede, the
difference between the two mean spins at the origin should vanish.
The next result gives a lower bound on its mean square instead.
\begin{samepage}
\begin{theorem}[Deterministic exteriors]\label{th:weak}
Use the ordinary distance on $\Z$, no external field, and all interactions
meeting the finite interval. For every $1/2<\sigma<1$ and every sufficiently
large fixed $\beta$ there are deterministic nested intervals $I_n\uparrow\Z$
such that, for the plus and minus exteriors on the same disorder,
\begin{equation}\label{eq:origin}
    \E\big(\ang{s_0}_{I_n,+}-\ang{s_0}_{I_n,-}\big)^2\ge 2
                         \qquad(n\ge1).
\end{equation}
Almost surely the two laws do not approach one another on all local tests.
\end{theorem}
\end{samepage}

Weak uniqueness in the sense of Gandolfi, Newman and Stein
\cite[p.~372]{GNS} would give a common almost sure limit for
prescribed boundaries and exhaustions independent of the disorder.
Here, almost surely, some local test has an expectation gap that fails
to tend to zero. Section~\ref{sec:limits} studies oscillations at a fixed
site even with a single exterior.

\newpage
\head{Predictions and a related transition}
Kotliar, Anderson and Stein \cite{KAS} predicted a positive-temperature
transition for $1/2<\sigma<1$. For Gaussian rings with normalized
couplings and chord distance, Katzgraber and Young \cite[Fig.~2]{KY}
observed zero-field finite-size crossings on both sides of $\sigma=2/3$.
We use the shorter arc length on a cycle, as in Read
\cite[p.~1]{Read} for odd $L$, and treat both parities. Our bounds
separate two temperature regimes without locating the transition.

A distinction between models is important here. On the Nishimori line
studied by Okuyama and Ohzeki \cite[arXiv v2, Thms.~2--3 and Cor.~4]{OO},
a bond at distance $r$ has mean $4\beta r^{-\alpha}$ and variance
$4r^{-\alpha}$. They proved a transition for $1<\alpha<3/2$.
Our bonds have mean zero and variance $r^{-\alpha}$ with
$\alpha=2\sigma$.

\head{The role of a fixed exterior}
Gandolfi, Newman and Stein \cite[Sec.~2]{GNS} showed that boundaries
chosen using the couplings can produce many states even at high
temperature. For boundaries independent of the couplings, Fr\"ohlich
and Zegarlinski \cite[Thm.~1, Prop.~2.1 and proof of Cor.~2.2]{FZ} obtained
high-temperature decay of boundary effects on local expectations in
mean square under moment assumptions covering Gaussians. Their almost
sure convergence argument uses a suitable sequence of volumes. For a
fixed exterior one can first remove the outer cutoff at fixed volume by
square summability of the couplings and bounded convergence.

Pei \cite[Open Problem~12.19(b)]{Pei} asks whether weak uniqueness
fails at low temperature for some symmetric chain with $1<\alpha\le2$.
Theorem~\ref{th:weak} proves failure for Gaussian couplings throughout
$1<\alpha<2$. The two constant exteriors already suffice.

\head{Two questions about the method}
Does a linear Gaussian field alone suppress negative inner products
of independent samples from the tilted law? Panchenko
\cite[General remarks (i)]{Pan} asked this for arbitrary probability
measures on a sphere. Theorem~\ref{th:positivity} gives a uniform
bound on the expected negative part, including for measures on the ball.

Can the overlap loss be controlled in the hierarchical model without
adding a perturbation? Pei \cite[Open Problem~12.14]{Pei} asks for a
low-temperature bound strictly below one on the limsup of the expected total loss.
Corollary~\ref{cor:hea} shows that the expected total loss tends to zero
uniformly in the number of levels as temperature tends to zero.

\head{Two refinements}
For bond laws with atoms, ties can persist in a short chain even at zero
temperature. Section~\ref{sec:finite} explains why the joint limit in
Theorem~\ref{th:finite} is needed. For the infinite line,
Corollary~\ref{cor:sites} shows that for almost every state sampled
from the conditional limit distribution, breaking spin-reversal
symmetry is equivalent to having a nonzero mean spin at every site.

\noindent\textbf{Formal verification in Lean 4}\par
\noindent{\small The accompanying \href{https://github.com/ChanTinPing/QRS/blob/b094e0aa2f20115b3b416acfb4daa7f3ff7c385d/papers/spin-glass/attachments/VERIFICATION.md}{Lean~4 proofs}
cover all five theorems, Lemma~\ref{lem:pair},
Corollaries~\ref{cor:hea} and~\ref{cor:sites} and the conclusions of both appendices. The Lean 4.34.1 kernel replay covered 211 local modules. The \href{https://github.com/ChanTinPing/QRS/blob/b094e0aa2f20115b3b416acfb4daa7f3ff7c385d/lean/lean-4.34.1/proofs/spin-glass/SpinGlass.lean}{import file}
collects the results. See \href{https://github.com/ChanTinPing/QRS/blob/b094e0aa2f20115b3b416acfb4daa7f3ff7c385d/lean/lean-4.34.1/proofs/spin-glass/FiniteVariance.lean}{\texttt{FiniteVariance.lean}}
for i.i.d. centered bond variables of finite positive variance and
\href{https://github.com/ChanTinPing/QRS/blob/b094e0aa2f20115b3b416acfb4daa7f3ff7c385d/lean/lean-4.34.1/proofs/spin-glass/GibbsLimits.lean}{\texttt{GibbsLimits.lean}} for the limiting Gibbs laws.
See also the \href{https://github.com/ChanTinPing/QRS/blob/b094e0aa2f20115b3b416acfb4daa7f3ff7c385d/lean/lean-4.34.1/proofs/spin-glass/Metastate.lean}{joint limit theorem},
\href{https://github.com/ChanTinPing/QRS/blob/b094e0aa2f20115b3b416acfb4daa7f3ff7c385d/papers/spin-glass/attachments/FORMALIZATION.md}{index of formulas},
\href{https://github.com/ChanTinPing/QRS/blob/b094e0aa2f20115b3b416acfb4daa7f3ff7c385d/lean/lean-4.34.1/proofs/spin-glass/REPLAY.md}{verification instructions},
and \href{https://github.com/ChanTinPing/QRS/blob/b094e0aa2f20115b3b416acfb4daa7f3ff7c385d/lean/lean-4.34.1/proofs/spin-glass/checks/windows-2026-12-17-full/README.md}{kernel replay logs}.\par}

\newpage
\section{Two replicas in one linear Gaussian field}\label{sec:pair}

Let $\nu$ be any Borel probability on the closed unit ball of $\R^d$.
Write $\nu_h(du)\propto e^{h\cdot u}\nu(du)$ for its normalized tilt.
For two independent draws $u,v$ from $\nu_h$, their mean inner product
is the squared norm of the mean vector. This is always nonnegative,
yet for an equal mixture of two opposite unit vectors the inner product
is $-1$ half the time. We need to detect such pairs even when positive
pairs compensate for them in the mean.

We give a pair an extra factor $e^{-a u\cdot v}$, which amplifies negative
inner products. We first control the expected log of the resulting
normalizing factor. Here $h=\lambda X$ and $X$ retains its Gaussian law.

\begin{lemma}[Signed log moment]\label{lem:pair}
For a standard Gaussian vector $X$, $\lambda>0$ and $a\ge0$,
\begin{equation}\label{eq:log}
 \E\log\int e^{-a u\cdot v}\nu_{\lambda X}(du)\nu_{\lambda X}(dv)
          \le 12a^2/\lambda .
\end{equation}
A deterministic field added to both inputs may be absorbed into $\nu$.
\end{lemma}

The two samples in the lemma use identical fields. The proof first
allows the fields to differ. Swapping the partners of two pairs shows
that reducing the correlation between fields gives an upper bound.
This leaves enough independent noise for a Gaussian shift. Its cost
will bound the curvature in $a$ after averaging over correlations.

\subsection{The two pairings}
First assume the support of $\nu$ is finite.
Take jointly Gaussian $X,Y$, each standard, with cross covariance
$r I_d$ for $0\le r\le1$.
Write $\mu_X=\nu_{\lambda X}$ and $\mu_Y=\nu_{\lambda Y}$. Put $q=u\cdot v$ and
\[
 F(a,r)=\E\log\int e^{-a q}\mu_X(du)\mu_Y(dv).
\]
At fixed fields use $\langle\cdot\rangle_*$ for the probability proportional to
$e^{-a q}\mu_X(du)\mu_Y(dv)$. Use two independent pairs $(u,v),(u',v')$
from this law when needed. Let $q'=u'\cdot v'$ and $D_*=(u-u')\cdot(v-v')$.
Then
\begin{equation}\label{eq:signs}
 \ang{D_*}_*\le0,\qquad \ang{(2-q-q')D_*}_*\le0.
\end{equation}
Indeed interchanging $v,v'$ negates $D_*$ and changes $q+q'$ to
$q+q'-D_*$. At fixed four labels the product of the untilted measures is
invariant. Both $e^{-ax}$ and $(2-x)e^{-ax}$ are nonincreasing on $[-2,2]$.
Averaging the two pairings proves both signs, including ties.

Gaussian covariance differentiation at $0<r<1$ gives
\begin{equation}\label{eq:differentiate}
   F_r=\tfrac12\lambda^2 \E\ang{D_*}_*\le0,\qquad
   F_{aa}=\E\big(\ang{q^2}_*-\ang q_*^2\big).
\end{equation}
For the first identity set $Y=rX+\sqrt{1-r^2}\,G$ with $G$ an independent
standard Gaussian. Differentiate in $r$ and integrate by parts in $X,G$.
The pure $Y$ derivatives cancel, leaving the trace of the mixed $X,Y$
derivatives of the logarithm. The marginal log partitions have zero mixed
derivative. The joint term contributes
$\lambda^2(\ang q_*-\ang u_*\cdot\ang v_*)$.
The second identity is ordinary differentiation of a log partition.
All field derivatives used here are bounded at fixed parameters and
dimension, since the vectors have norm at most one. The bound $|F|\le a$
and continuity extend monotonicity to the endpoints.

\subsection{A shift with a different denominator at each label}
For $0\le r\le1/2$ and $0\le a\le\lambda/2$, let
\[
   s^2=1-r^2,\qquad k=\lambda s^2>a,\qquad
   Z=-(X-rY)\cdot v-(Y-rX)\cdot u .
\]
Why pair each residual field with the other sample? Integration by
parts in the next subsection will express $\E\ang Z_*$ in terms of $F_r$
and bound $F_{aa}$ from above using $\E\ang{(1-q)Z}_*$.
Since $(1-q)Z\le 2Z+2Z_-$, only the negative part needs a separate
estimate.

We claim $\E\ang{Z_-}_*\le 2\sqrt e$. To treat the first term in $-Z$,
condition on $Y$ and denote by $p_X(v)$ the density of the tilted second
marginal with respect to $\mu_Y$. Translating the conditional Gaussian
$X\sim N(rY,s^2 I_d)$ at each fixed label $v$ gives
\begin{equation}\label{eq:translate}
 \E\left[\ang{e^{(X-rY)\cdot v}}_*\mid Y\right]
   =\E\left[\int e^{s^2\|v\|^2/2}\,p_{X+s^2v}(v)\,\mu_Y(dv)\ \middle|\ Y\right].
\end{equation}
Each label $v$ now has its own normalizer. A single probability density
will dominate all these shifted values, giving at every fixed $X,Y$
\begin{equation}\label{eq:shift}
       \int p_{X+s^2v}(v)\,\mu_Y(dv)\le1 .
\end{equation}
To see this, set $G(z)=\int e^{z\cdot u}\mu_X(du)$. Inserting the shift
cancels the factor $G(kv)$ in the marginal and gives
\[
 p_{X+s^2v}(v)=\frac{G((k-a)v)}{\int G(kv-aw)\,\mu_Y(dw)} .
\]
By convexity of $\log G$ at the point
$(k-a)v=\frac{k-a}{k}(kv-aw)+\frac a k(k-a)w$,
\[
 G(kv-aw)\ge G((k-a)v)^{k/(k-a)}G((k-a)w)^{-a/(k-a)} .
\]
Hence the shifted density is bounded by $G((k-a)v)^{-a/(k-a)}$ divided by
the integral of this function against $\mu_Y$. This proves \eqref{eq:shift}.
All terms are positive and finite. The exponential moment in
\eqref{eq:translate} is at most $\sqrt e$, as is its counterpart with the fields
exchanged. Since $x_+\le e^x$, the claim follows.

\subsection{Averaging a curvature bound}
Gaussian integration by parts with $X-rY$ differentiates only $X$ with
factor $s^2$. The analogous statement holds with $X,Y$ exchanged.
Differentiating a thermal mean in $X_i$ inserts a covariance with
$\lambda u_i$. Thus, for $\phi=1-q$,
\begin{align}
 \E\ang{Z}_*&=-\lambda s^2\,\E\ang{D_*}_*,\label{eq:ibp}\\
 \frac{\E\ang{\phi Z}_*}{\lambda s^2}
   &=-\E\ang{\phi(2q-u'\cdot v-u\cdot v')}_* \notag\\
   &= F_{aa}-\tfrac12\E\ang{(2-q-q')D_*}_* .\label{eq:weighted}
\end{align}
Indeed the expression multiplying $\phi$ in parentheses is $D_*+q-q'$.
The $D_*$ term is symmetrized by exchanging the two entire pairs.
The remaining contribution is the thermal variance.

By \eqref{eq:signs} the last line of \eqref{eq:weighted} is at least $F_{aa}$.
As $0\le\phi\le2$, $\phi Z\le2Z+2Z_-$. Together with \eqref{eq:ibp},
\eqref{eq:differentiate} and $s^2\ge3/4$ this gives
\[
 F_{aa}\le-\frac{4}{\lambda^2}F_r+\frac{16\sqrt e}{3\lambda}.
\]
Let $\bar F(a)=2\int_0^{1/2}F(a,r)\dd r$. On $0\le a\le\lambda/2$ we have
\[
 \bar F''(a)\le \frac{8}{\lambda^2}\big(F(a,0)-F(a,1/2)\big)
                +\frac{16\sqrt e}{3\lambda}
 \le\frac{16a}{\lambda^2}+\frac{16\sqrt e}{3\lambda}\le\frac{17}{\lambda}.
\]
The two $a$ derivatives are bounded uniformly on this interval. Also
$\bar F(0)=0$ and $\bar F'(0)\le0$. At zero tilt the two labels are independent
given the fields. Represent the fields as a common Gaussian of covariance
$rI_d$ plus independent residuals of covariance $(1-r)I_d$. Conditioning on
the common part turns their expected inner product into a squared norm.
Integrating twice now yields $F(a,1)\le\bar F(a)\le17a^2/(2\lambda)$.
For $a>\lambda/2$ use $F(a,1)\le a$.

For a general prior approximate its unit-ball-valued vector almost
surely by simple vectors in the same ball. At each fixed field the
numerator and both normalizers converge by bounded convergence, and
the limiting normalizers are positive. The logarithm lies in $[-a,a]$,
so bounded convergence also applies to the field average. This proves
Lemma~\ref{lem:pair}. \hfill$\square$

\section{From a signed estimate to positivity}\label{sec:local}

The log moment in Lemma~\ref{lem:pair} can be negative for some
fields and positive for others. To control negative overlaps we need
an upper bound on its \emph{positive part} before averaging over fields.
We now write $v$ for the full field strength and $u,w$ for the two
sampled vectors.

For $v>0$ put $R=\log v$ and define the nonincreasing function
\begin{equation}\label{eq:D}
  D(v)=
  \begin{cases}
       1,&R<32,\\
       \min\{1,(8\log R+17)/R\},&R\ge32 .
  \end{cases}
\end{equation}

\begin{theorem}[Linear positivity]\label{th:positivity}
For any probability $\nu$ on the unit ball in any finite dimension and
standard Gaussian $G$,
\begin{equation}\label{eq:positive}
    \E\int (u\cdot w)_-\,\nu_{vG}(du)\nu_{vG}(dw)\le D(v).
\end{equation}
\end{theorem}

For $\epsilon>0$, Markov's inequality gives
$\E\nu_{vG}^{\otimes2}\{u\cdot w\le-\epsilon\}\le D(v)/\epsilon\le\epsilon$
once $D(v)\le\epsilon^2$. On the sphere this answers Panchenko's
question about a linear perturbation \cite[General remarks (i), p.~403]{Pan}.
His Theorem~1 uses a
series of Gaussian processes of different orders and random coefficients.
The field here has a single deterministic strength. Appendix~\ref{app:rate}
gives a power law for each fixed threshold.

\begin{proof}
We may prove the bound first for finite priors. The same approximation
as in Lemma~\ref{lem:pair} applies to the bounded continuous function
$(u\cdot w)_-$.
Set $A_a(h)=a^{-1}\log\int e^{-a u\cdot w}\nu_h(du)\nu_h(dw)$ for $a>0$.
This belongs to $[-1,1]$ and is nondecreasing in $a$ by convexity of the log
moment through the origin. Its gradient in $h$ is bounded in norm by $4/a$.
After multiplication by $a$, the gradient is a difference of two means of
$u+w$.

The two useful estimates for $A_a$ favor different values of $a$.
For a Gaussian component of strength $\lambda$, the lemma gives a small
upper bound on the mean when $a\ll\lambda$. The gradient bound gives
small fluctuations when $a\gg\lambda$. We compare two parameters
$a\ll\lambda\ll b$ in the same field. The cost is the increase from
$A_a$ to $A_b$, which we can sum over consecutive choices of parameters.

Let $H=B+\lambda X$ have law $vG$, where $0<\lambda\le v$, $X$ is standard
normal and $B$ is an independent centered Gaussian of covariance
$(v^2-\lambda^2)I_d$. For $b>a$ we have
\[
 \E[A_a(H)\mid B]\le12a/\lambda,\qquad
 \E\big[|A_b(H)-\E[A_b(H)\mid B]|\mid B\big]\le4\lambda/b .
\]
The first follows from Lemma~\ref{lem:pair}. For the second use Gaussian
Poincar\'e, $\var f(X)\le\E\|\nabla f(X)\|^2$. Indeed for the correlated
pair $X,Y$ of Section~\ref{sec:pair}, the derivative of $\E f(X)f(Y)$ in $r$
is $\E\,\nabla f(X)\cdot\nabla f(Y)$. Apply Cauchy--Schwarz and integrate
from zero to one. All functions used here have bounded field derivatives
of orders one and two with each parameter fixed.

Conditionally on $B$, the positive part of the mean of $A_b$ is at most
the mean of $A_b-A_a$ plus $12a/\lambda$, since $A_b-A_a\ge0$. Taking
positive parts is $1$-Lipschitz. Thus
\begin{equation}\label{eq:local}
 \E(A_b(H))_+\le\E(A_b(H)-A_a(H))+12a/\lambda+4\lambda/b .
\end{equation}
Every term on the two sides uses the same marginal law of $H$. The split
may be chosen anew at every application.

Suppose $R\ge32$. Set $a_j=R^{2j+1}$, $\lambda_j=R^{2j+2}$ and
$M=\lfloor R/(2\log R)\rfloor$. For $0\le j<M$ we have $\lambda_j\le v$.
Use \eqref{eq:local} with $a=a_j$, $b=a_{j+1}$ and $\lambda=\lambda_j$.
Each left side is at least $\E(A_R(H))_+$. The increases telescope to at
most two, so
\[
 \E(A_R(H))_+\le 2/M+16/R\le(8\log R+16)/R .
\]
Finally, at fixed $h$ and with $q=u\cdot w$, Jensen's inequality gives
\[
 \int q_-\dd\nu_h^{\otimes2}
  \le R^{-1}\log\int e^{R q_-}\dd\nu_h^{\otimes2}
  \le R^{-1}\log(1+e^{R A_R(h)})\le(A_R(h))_++R^{-1}\log 2 .
\]
Combine the bounds with $q_-\le1$. Monotonicity of $D$ follows by
differentiation on $R\ge32$ and the cap at one.
\end{proof}

\section{Order on a line or cycle}\label{sec:chain}

Theorem~\ref{th:positivity} lets us bound cancellation for one pair of blocks.
Then a deterministic averaging argument converts the pair bounds into
an estimate for the entire chain.

\subsection{The full rectangle of crossing edges}

Let $A,B$ be disjoint nonempty sets of $m,n$ sites in an interval of length
$N$ in the usual ordering. Every crossing edge has Gaussian variance at
least $N^{-2\sigma}$ before multiplication by $\beta^2$, for either distance.
Split this variance off independently on every such edge. Condition on
everything except the selected summands. The Gibbs distribution with these
summands removed induces a prior on the unit sphere via
\[
   u(s)=\frac{1}{\sqrt{mn}}\big(s_i s_j\big)_{i\in A,j\in B}.
\]
Restoring the summands tilts the prior by a standard linear Gaussian field
of strength $\beta N^{-\sigma}\sqrt{mn}$. Since $u(s)\cdot u(t)=q_Aq_B$,
Theorem~\ref{th:positivity} yields
\begin{equation}\label{eq:cross}
  \E\ang{(q_Aq_B)_-}\le D(\beta N^{-\sigma}\sqrt{mn}) .
\end{equation}
Other edges, even those leaving the parent, remain in the prior. Different
uses of \eqref{eq:cross} concern the same original law. They need no common
choice of independent splittings.

\subsection{Partition and loss}
For two equal halves with opposite signs the loss is the smaller of
$|q_A|$ and $|q_B|$, hence at most $\sqrt{(q_Aq_B)_-}$. We need a
version of this fact for many children of possibly unequal sizes.

Write $\delta=(1-\sigma)/2$ and $\rho=1-\delta/2$. Recursively split
each interval $I$ of length $N\ge2$ into $b=\lceil N^\delta\rceil$
consecutive children with sizes differing by at most one. Stop at
singletons. Then $2\le b\le N$ and every child size $m$ satisfies
\begin{equation}\label{eq:length}
        N^{1-\delta}/4\le m\le N^\rho .
\end{equation}
For the lower bound use $b\le2N^\delta$ and $\lfloor N/b\rfloor\ge N/(2b)$.
For the upper bound, $m\sqrt b\le N$ is immediate for $m=1$. For $m\ge2$,
\[
  N\ge(m-1)b+1
      =m\sqrt b+(\sqrt b-1)((m-1)\sqrt b-1)\ge m\sqrt b.
\]
Now $b\ge N^\delta$ gives $m\le N^\rho$.

For weights $w_A=|A|/N$ on the children define
$S=\sum_A w_A|q_A|$ and $\ell_I=S-|q_I|$. Since $q_I=\sum_A w_A q_A$,
\begin{equation}\label{eq:loss}
   \ell_I^2\le S^2-q_I^2
        =2\sum_{A,B}w_A w_B(q_Aq_B)_- .
\end{equation}
The sum uses ordered pairs, the diagonal vanishes, and the total weight
is one. By \eqref{eq:length}, every distinct pair has field strength at least
$\beta N^{1-\delta-\sigma}/4=\beta N^\delta/4$. Consequently
\begin{equation}\label{eq:lossbound}
  \E\ang{\ell_I}\le \sqrt{2D(\beta N^\delta/4)} .
\end{equation}
There is no factor growing with the number of children.

\subsection{Summation over arbitrary lengths}
Since $|q_i|=1$, the losses telescope exactly,
\[
  1-|q|=\sum_{I:\,|I|\ge2}\frac{|I|}{L}\,\ell_I .
\]
This is the average over sites of the loss along the path from that site to
the root. Starting at the smallest nonsingleton on a path, the $j$th block
has $\log N_j\ge\rho^{-j}\log 2$ for $j\ge0$ by \eqref{eq:length}. Thus
\begin{equation}\label{eq:series}
 1-\E\ang{|q|}\le \sample
 :=\sum_{j\ge0}\sqrt{2D\!\left((\beta/4)
       \exp(\delta\rho^{-j}\log 2)\right)} .
\end{equation}
For $R\ge32$ the expression in \eqref{eq:D} is at most $25/\sqrt R$.
For $B=\log(\beta/4)\ge32$, use
$B+\delta\rho^{-j}\log2\ge (B\delta\log2)^{1/2}\rho^{-j/2}$. In particular
\begin{equation}\label{eq:major}
       \sample\le
     \frac{\sqrt{50}\,(B\delta\log 2)^{-1/8}}{1-\rho^{1/8}}
           \longrightarrow 0 .
\end{equation}
Jensen gives $\E\ang{q^2}\ge(1-\sample)_+^2$. This proves the
low-temperature part of Theorem~\ref{th:order}.

\head{All pairs on the cycle}
For $W=1$, set $G_{xy}=\E\ang{s_xs_y}^2$. The quantity
$1-G_{xy}=2\PP(q_x\ne q_y)$ obeys the triangle inequality. Average through
a uniform third site. By rotational invariance the row means of $G$ are all
$\E\ang{q^2}$, hence
\begin{equation}\label{eq:transitive}
  1-G_{xy}\le 2(1-\E\ang{q^2}) \quad\text{for every }x,y.
\end{equation}
At sufficiently low temperature the disorder-averaged squared
correlation thus has a positive lower bound uniform in distance and length.

\subsection{A high-temperature estimate for the same observable}

On any finite graph with $W=1$, let $w_{xj}=w_{jx}$ be the variance of
the independent centered Gaussian interaction in the exponent, $w_{xx}=0$,
and $\eta=\max_x\sum_j w_{xj}$. Put $m_{xy}=\ang{s_xs_y}$.
For $x\ne y$ condition on all couplings off the star of $x$. Reversing
the signs on this star amounts to flipping $s_x$, so $m_{xy}$ has
conditional mean zero. Its derivative in the standard normal on edge $xj$
is $\sqrt{w_{xj}}(m_{yj}-m_{xy}m_{xj})$. Gaussian Poincar\'e gives
\[
     G_{xy}\le 2\sum_j w_{xj}(G_{yj}+G_{xy}).
\]
Summing over $x\ne y$ and using $G_{yy}=1$ yields, for $\eta<1/4$,
\begin{equation}\label{eq:hot}
 \max_y\sum_x G_{xy}\le\frac{1-2\eta}{1-4\eta},
 \qquad \E\ang{q^2}\le\frac{1-2\eta}{(1-4\eta)L}.
\end{equation}
For the chain $\eta\le 2\beta^2\sum_{r\ge1}r^{-2\sigma}$. This proves the
remaining assertion in Theorem~\ref{th:order}.

A stronger row bound also follows from Pei's multigraph estimate
\cite[Prop.~5.1, (31)]{Blue}. To see this, approximate edge $xj$ by
$\lfloor w_{xj}/h\rfloor$ independent parallel Gaussian bonds of variance
$h$ in the exponent. For the maximum degree $\Delta_h$ (raised to two
if smaller), $h\Delta_h\to\eta$ as $h\downarrow0$. In Pei's notation
$\beta=1$ and $F(2)=e^{2h}$. Bounded convergence on the fixed graph
gives the row bound $2/(3-e^{2\eta})$ for $e^{2\eta}<3$. For $\eta<1/4$
this implies \eqref{eq:hot} since $e^{2\eta}\le(1-2\eta)^{-1}$.
The same approximation with standard Gaussians and inverse temperature
$\sqrt h$ in \cite[Thm.~1]{Decay} gives a uniform row bound for
$\eta\le0.617$. Indeed $h(\Delta_h-1)\le0.617$ for small $h$, so take
graph distance at least one and add the diagonal term.

\section{From a volume average to one fixed site}\label{sec:weak}

A large absolute overlap leaves the relative sign of two replicas
undetermined. A fixed exterior gives us a reference sign. Since
$q=|q|-2q_-$, controlling $q_-$ will turn the absolute overlap bound
into a statement about the signed overlap. By independence of the
replicas, its mean is the spatial average of squared one-site means.
For comparison, Pei \cite[Thm.~7]{Field} bounds the mean overlap in a
common Gaussian field of equal site variances using the zero-field second
moment. Here the variances can depend on the site.

For a finite interval $I$ of length $L$ in $\Z$ fix all exterior spins to $+1$.
The extra exponent is $\beta\sum_{i\in I}h_i s_i$ with
\[
 h_i=\sum_{j\notin I}|i-j|^{-\sigma}g_{ij}.
\]
Set $g_{ji}=g_{ij}$. Taking the first $n$ exterior sites on each side of $I$
gives convergence almost surely and in $L^2$ by square summability.
Within $I$ the fields are independent of each other and of all internal
edges. The first $L$ sites on the right lie within $2L$ of every $i\in I$,
so $\var h_i\ge 2^{-2\sigma}L^{1-2\sigma}$. Volumes share the disorder.

Split off precisely this much independent variance at each site. With the
unit vector $s_I/\sqrt L$, Theorem~\ref{th:positivity} gives
\[
    \E\ang{q_-}_{I,+}\le D(\beta\,2^{-\sigma} L^{1-\sigma}).
\]
The external-field weight is independent of the internal couplings, so
\eqref{eq:series} also applies to $|q|$. For $m_{I,i}^+=\ang{s_i}_{I,+}$,
\begin{equation}\label{eq:mags}
 \frac{1}{L}\sum_{i\in I}\E(m_{I,i}^+)^2=\E\ang q_{I,+}
 \ge 1-\sample-2D(\beta\,2^{-\sigma} L^{1-\sigma}).
\end{equation}
By \eqref{eq:major} the last bound is at least $3/4$ simultaneously for all
$L$ once $\beta$ is large enough.

\head{Selection before sampling}
Take $L_n=4^n$, $n\ge1$. In $[1,L_n]$ at least one of the middle $L_n/2$
sites has expected squared magnetization at least $1/2$, since the omitted
sites contribute at most $L_n/2$ in total. Choose such a site $i_n$
using the expectations. Translate by $-i_n$ to form $I_n$. The two
endpoints have absolute values in $[L_n/4,3L_n/4]$. Hence the intervals are
nested and exhaust $\Z$. By stationarity the bound holds at zero on $I_n$.
Global reversal gives $\ang{s_0}_{I_n,-}=-\ang{s_0}_{I_n,+}$ at identical
couplings. This proves \eqref{eq:origin}. In particular this difference does
not converge to zero in probability, since it is bounded.

\head{A tail event}
Let $E$ be the event that the two measures approach one another on
every spin product. Equivalently they agree asymptotically on each
cylinder indicator, since these tests span the same local functions.
Altering finitely many couplings eventually changes only internal edges,
so both measures are reweighted by the same positive bounded cylinder
function with bounded reciprocal. For a local test $f$, the new expectation
is $\mu(fw)/\mu(w)$. Convergence of all local differences implies convergence
after reweighting, and the converse follows using $1/w$. The convergence
set of the exterior series is likewise unchanged. Thus $E$ is a tail event
up to null sets, and \eqref{eq:origin} excludes probability one. Kolmogorov's
zero--one law proves Theorem~\ref{th:weak}. Compare the finite-change
argument for convergence in Newman and Stein \cite[Thm.~1]{NS92}.

\section{The unperturbed hierarchical model}\label{sec:hea}

Here the interactions themselves have a binary hierarchy. We can
group several levels when estimating the loss while leaving every
interaction in the Hamiltonian unchanged.

Consider $2^n$ spins with the Gibbs exponent of the hierarchical
Edwards--Anderson model of Franz, J\"org and Parisi
\cite[Sec.~3]{FJP}, in the convention of \cite[Def.~1]{CBG},
\[
 \beta\sum_{k=1}^n2^{-k\sigma}\sum_{I:\,|I|=2^k}
            \sum_{i<j,\ i,j\in I}g_{I,ij}s_i s_j .
\]
Here $I$ runs over dyadic blocks at level $k$. The standard normals are
independent even across occurrences of the same edge at different levels.
For the two immediate halves $I_1,I_2$ of $I$ let its binary loss be
$\min(|q_{I_1}|,|q_{I_2}|)\one_{\{q_{I_1}q_{I_2}<0\}}$, and let
$\bar\ell_k$ average this loss over the $2^{n-k}$ blocks at level~$k$.

\begin{corollary}\label{cor:hea}
For every $1/2<\sigma<1$ the unperturbed model satisfies
\[
 \lim_{\beta\to\infty}\sup_{n\ge0}\sum_{k=1}^n\E\ang{\bar\ell_k}=0,\qquad
 \lim_{\beta\to\infty}\inf_{n\ge0}\E\ang{q^2}=1 .
\]
At sufficiently small fixed $\beta$, $\E\ang{q^2}=O(2^{-n})$.
\end{corollary}
\begin{proof}
For a fixed pair $i<j$ there is at most one common block at each
level. Summing its independent Gaussian contributions gives a centered
Gaussian of variance
\[
  w_{ij}=\beta^2\sum_{k=1}^n 2^{-2k\sigma}
   \one_{\{\lfloor(i-1)/2^k\rfloor=\lfloor(j-1)/2^k\rfloor\}} .
\]
Different pairs use disjoint sets of normals. Thus replacing the
coefficients by independent $\sqrt{w_{ij}}\,g_{ij}$ preserves the joint
law of all energies and hence every averaged replica observable.

Set $\delta=(1-\sigma)/2$. In a block $I$ of size $N=2^k>1$, use
all dyadic descendants of size $m=2^{\lfloor(1-\delta)k\rfloor}$.
For two distinct descendants, level $k$ contributes an independent
Gaussian rectangle of strength
$\beta N^{-\sigma}m\ge(\beta/2)N^\delta$ on the normalized tensor.
By \eqref{eq:loss}, if $d_I=1-\E\ang{|q_I|}$, then some descendant
$A$ satisfies
\[
  d_I\le d_A+\sqrt{2D((\beta/2)N^\delta)} .
\]
Indeed the inequality holds with the average of $d_A$ on the right.
Iterate down to a singleton, where the deficit is zero. Since
$m\le N^{1-\delta}$, the scale sum in \eqref{eq:series}--\eqref{eq:major}
with $\beta$ replaced by $2\beta$ and $\rho$ by $1-\delta$ bounds
$1-\E\ang{|q|}$ uniformly in $n$.

For the original binary splits, the loss on each block is precisely
$(|q_{I_1}|+|q_{I_2}|)/2-|q_I|$. Thus $\sum_{k=1}^n\bar\ell_k=1-|q|$
on every pair of configurations \cite[Lemma~12.12]{Pei}. Grouping
the intervening levels into the jumps above gives the same identity,
since each jump telescopes between its two endpoint levels. This proves
the first limit, and $1-q^2\le2(1-|q|)$ gives the second. Finally, with
$r=2^{1-2\sigma}<1$, each variance row sum is at most
$\beta^2\sum_{k=1}^n(2^k-1)2^{-2k\sigma}\le\beta^2/(1-r)$.
For $|\beta|\le\sqrt{(1-r)/32}$, \eqref{eq:hot} gives
$\E\ang{q^2}\le2\cdot2^{-n}$.
\end{proof}
Pei \cite[Thm.~12.13]{Pei} obtains order under an integrability
hypothesis with a mixed perturbation added to the blocks. The corollary
proves the unperturbed alternative in \cite[Open Problem~12.14]{Pei}.
The integrability question for the mixed perturbation remains open here.
In a related hierarchy with only cross edges added at each split,
Franz, Parisi and Ricci-Tersenghi \cite[arXiv v2, p.~5, (20)]{FPR} identify
the product of the two overlaps in the covariance and study the mean
square of their difference.

Label the leaves by the $n$ bits of $i-1$. Flipping
the same subset of bits on every leaf preserves agreement of each prefix,
hence every $w_{ij}$. These permutations act transitively, so
\eqref{eq:transitive} holds here as well.

\section{Disorder of finite variance}\label{sec:finite}

Replace $g_{ij}$ in \eqref{eq:ising} by independent copies of a real random
variable $X$ with mean zero and finite positive variance. Constants in this
section may depend on the law and on $\sigma$. Both segments and cycles
retain the independent prior $W$ of \eqref{eq:ising}.

Two features of the Gaussian proof need substitutes. On large
intervals we can replace many weak bonds by variables with a Gaussian
component, provided we control the total replacement error. On short
intervals individual bonds can be strong. There we bound the overlap
directly from the response of a spin pair to its own coupling. The
partition in Section~\ref{sec:finite}.3 separates the two regimes.

\begin{theorem}\label{th:finite}
For either distance and $1/2<\sigma<1$,
\[
  \lim_{\substack{L\to\infty\\\beta\to\infty}}
             \inf_W\E\ang{q^2}=1 .
\]
This is a joint limit. For atomless laws the limit as $\beta\to\infty$ is
uniform over all lengths. For every law as above at all sufficiently large
fixed $\beta$ the zero-field infinite chain fails weak uniqueness along
deterministic intervals with plus and minus exteriors.
\end{theorem}

\subsection{A coupled replacement with two moments}

There is a way to introduce Gaussian noise on every crossing edge
without requiring a third moment. Write
\[
 h(x)=x-\frac{x}{1+|x|},\qquad R=h(X)-\E h(X),\qquad
 \tau^2=\E X^2-\E R^2 .
\]
Since $|h(x)|<|x|$ for $x\ne0$, we have $\tau^2>0$.
Moreover $|R-X|\le2$ by centering. For a standard normal $G$
independent of $X$, let $Y=R+\tau G$. Then $Y$ and $X$ have the
same first two moments, and
\[
 \E\big[(X^2+Y^2)|X-Y|\big]<\infty .
\]
Indeed $|X-Y|\le 2+\tau |G|$ and $Y^2\le 2X^2+2(2+\tau|G|)^2$.

For disjoint nonempty sets $A,B$ of sizes $m,n$, put $M=mn$.
Suppose their crossing distances lie in $[r,R_1]$, $0<r\le R_1$.
The remaining weight can be arbitrary and independent of the
crossings. In particular the spins in $B$ may all be fixed at $+1$.
We claim that
\begin{equation}\label{eq:replace}
 \E\ang{(q_Aq_B)_-}
 \le D(\tau\beta R_1^{-\sigma}\sqrt M)
       + C M\beta^3 r^{-3\sigma}.
\end{equation}

Chatterjee's Lindeberg bound \cite[Thm.~1.1]{Ch} allows finite
second moments by truncating the error estimate.
The derivative bound below is the case $k=3$, $n=2$, $\gamma=1$ of
Auffinger and Chen \cite[Lemma~2]{AC}. Here we compare the Taylor remainders of the two coupled
inputs directly. This gives a cubic error in the bond strength with
only two moments.

Replace the crossing variables one at a time, using independent
copies of $(X,Y)$. With all other inputs fixed, the expectation $F(u)$
of $(q_Aq_B)_-$ is taken under a tilt by $e^{uT}$, where
$T=s_i s_j+t_i t_j$ denotes the two-replica bond observable.
Since $|T|\le2$, differentiating a normalized expectation inserts a
covariance with $T$. At each step take two independent copies of the
current sample. Multiply the observable on the first copy by the
difference of the two scores. Their sum is the score for the next
differentiation. Hence $|F'''|\le4\cdot8\cdot16=512$.

For $c=\beta d(i,j)^{-\sigma}$ subtract the quadratic Taylor
polynomial at zero before comparing the two inputs. The derivative
of the remainder at $u$ is bounded by $512u^2$. Consequently
\[
 \left| F(cY)-F(cX)-cF'(0)(Y-X)
           -\tfrac12c^2F''(0)(Y^2-X^2)\right|
 \le512c^3(X^2+Y^2)|X-Y|.
\]
Taking expectations cancels both polynomial terms. Summing over the
edges gives the second term in \eqref{eq:replace}. In the replaced law
condition on the residuals $R$ and split off Gaussian variance
$\tau^2\beta^2 R_1^{-2\sigma}$ on every edge. Applying
Theorem~\ref{th:positivity} to the same normalized tensor as in
\eqref{eq:cross} gives the first term.

\head{A prescribed conditional variance}
One can also use a bounded measurable set $S$ of mass $p>0$ and
positive conditional variance $\tau_0^2$. Leave $X$ unchanged off
$S$ and replace it by its conditional mean on $S$. The residual is
centered, its displacement is bounded and it releases variance
$p\tau_0^2$. Hence \eqref{eq:replace} holds with $\tau=\sqrt p\,\tau_0$
and a constant depending also on $S$. In particular the first term
can be bounded by $p^{-1}D(\tau_0\beta R_1^{-\sigma}\sqrt M)$.
Indeed $x^2D(x)$ is nondecreasing on $x>0$, as follows from
\eqref{eq:D} by differentiation on each branch.

\subsection{An estimate for terminal intervals}

Put $a(x)=\one_{\{x\ge0\}}$, $z(x)=a(x)-\E a(X)$ and
\[
 p=\min\{\E\min(1,X_+),\,\E\min(1,X_-)\}>0 .
\]
Both signs occur with positive probability. Freeze all inputs except
one $X_{ij}$ and write $m(x)=\ang{s_i s_j}$ when $X_{ij}=x$.
With $\theta=\beta d(i,j)^{-\sigma}$, partitioning the spin sum by
the sign of the bond gives
\[
 (1+m(y))(1-m(x))
   =e^{2\theta(y-x)}(1-m(y))(1+m(x)).
\]
This identity also covers a class of zero weight.
If $y\ge x$, the inequality $e^u\ge1+u$ gives
\[
 m(y)-m(x)\ge\theta(y-x)(1-m(y))(1+m(x))\ge0.
\]
With $t=\min(1,\theta(y-x))$ it follows that
$t(1-m(x)^2)$ and $t(1-m(y)^2)$ are at most $3(m(y)-m(x))$.
Indeed replacing one factor in the product on the right by its
value at the other endpoint costs at most $2(m(y)-m(x))$.

For fixed $x\ge0$ take $y=X'$ an independent copy of $X$ and use
the jump bound in the opposite order on $y<0$. There
$\min(1,\theta(x-y))\ge\min(1,\theta)\min(1,y_-)$.
For $x<0$ use the positive side instead. Integrating in $y$ and
then in $x$ gives
\[
 p\min(1,\theta)\E(1-m(X)^2)
 \le 3\E[(a(X)-a(X'))(m(X)-m(X'))]
 =6\E[z(X)m(X)] .
\]
Sum over the internal edges of an interval $I$ of length $n$.
The sum of the expectations on the far right, before the factor $6$,
is bounded by $\E\max_s\sum_{i<j\in I}z(X_{ij})s_i s_j\le3n^{3/2}$.
For this bound, at $t=n^{-1/2}$ each centered summand in $[-1,1]$
has exponential moment at most $\cosh t\le e^{t^2/2}$.
Sum the exponential over the $2^n$ sign choices and apply Jensen.
Since $\theta\ge\beta n^{-\sigma}$ and diagonal pairs contribute
zero to the deficit, this proves
\begin{equation}\label{eq:terminal}
  1-\E\ang{|q_I|}\le1-\E\ang{q_I^2}
       \le \frac{36}{p}\big(n^{-1/2}+\beta^{-1}n^{\sigma-1/2}\big).
\end{equation}

\head{A rank version}
There is a distribution-sensitive variant of the single-edge bound.
Put $z_*(x)=\tfrac12\E\operatorname{sgn}(x-X')$ with
$\operatorname{sgn}(0)=0$. It is centered at $X$. If $a,p_0>0$ and
$\min\{\PP(X\ge a),\PP(X\le-a)\}\ge p_0$, then
\[
 \E[z_*(X)m(X)]=\tfrac14\E|m(X)-m(X')|
 \ge\frac{p_0\tanh a}{8}\min(1,\theta)\,\E[1-m(X)^2].
\]
The equality follows by exchange and monotonicity. For each $x$, the
event $|X'-x|\ge a$ has probability at least $p_0$. On it the odds
identity gives $|m(X')-m(x)|\ge(1-m(x)^2)(1-e^{-2a\theta})/2$.
Use concavity in $\theta$ and $1-e^{-2a}\ge\tanh a$.

\subsection{The larger scales}

We want many weak edges between two children. Their combined Gaussian
field must grow, while the sum of the cubic errors must shrink. Nearby
children can violate the second requirement. We use the trivial bound for
them because their total weight in \eqref{eq:loss} is small.

Let $d=(1-\sigma)/32$, $y=\log\beta$ and $t=\log N$ for a parent
of length $N$. Take $y$ sufficiently large. Stop when
$y\ge 2\sigma t/3$. Otherwise set
\[
 x=N^{\sigma+d}/\beta,\qquad r=N^{1-d},\qquad b=\lceil N/x\rceil .
\]
Split into $b$ consecutive children as equally as possible.
Since $\log x\ge t/6$ and $2x\le r<N$, their sizes $m$ satisfy
$x/4\le m\le 2x$ and $t/12\le\log m\le(1-d)t$.

For counting close pairs, use a circle of length $N$ on the parent.
Its distance is no larger than either actual distance on that parent.
Mark distinct children if one of the two gaps between them on this
circle is less than $r$. Each child has length at most $r$, so all
points of a marked pair lie within circular distance at most $3r$
of one another. Counting possible second sites for each first site
bounds the total ordered weight of marked pairs by $16r/N$.
On those pairs use the bound one. On the others apply \eqref{eq:replace}
with $R_1=N$. The strength is at least $\tau N^d/4$, and
\[
 x^2(\beta r^{-\sigma})^3
  =\exp\big(y+(-\sigma+2d+3\sigma d)t\big)\le e^{-dt},
\]
since $6d\le\sigma/3$. From \eqref{eq:loss} we obtain
\begin{equation}\label{eq:large}
 \E\ang{\ell_I}
 \le \sqrt{2\big[D(\tau N^d/4)+(4C+16)N^{-d}\big]}
 \le C'(\log N)^{-1/4}.
\end{equation}
The last step uses $D(v)\le25/\sqrt{\log v}$ for $\log v\ge32$.

If $\log L\ge y/12$, every child reached by a split has log length
at least $y/12$, because the parent has $t>3y/(2\sigma)>y$.
At a terminal log length $t$ the right side of \eqref{eq:terminal}
is at most $(36/p)(e^{-t/2}+e^{-t/6})$. Along each path towards the root, log
lengths grow by a factor of at least $(1-d)^{-1}$. Thus the expected
losses along that path, including the terminal deficit, sum to at most
$C'(y/12)^{-1/4}/(1-(1-d)^{1/4})$. For $\log L<y/12$, apply
\eqref{eq:terminal} directly using $L^\sigma\le\beta$. Averaging over
the paths, and then over any independent prior, yields
\begin{equation}\label{eq:joint}
  1-\E\ang{|q|}\le C''\big(L^{-1/2}+(\log\beta)^{-1/4}\big).
\end{equation}
Use $1-q^2\le 2(1-|q|)$ for the joint limit.

For atomless laws apply the jump bound once more. When $x\le y$,
multiply $\theta(y-x)(1-m(y))(1+m(x))\le2$ by
$(1-m(x))(1+m(y))\le4$. By symmetry,
\[
 (1-m(x)^2)(1-m(y)^2)\le\frac{9}{1+\theta|x-y|}.
\]
Integrating over independent $X,X'$ bounds the square of
$\E(1-m(X)^2)$ by a quantity tending to zero uniformly in the
frozen inputs, by dominated convergence. Apply this to every edge
at the finitely many short lengths and \eqref{eq:joint} to the rest.

A complementary estimate describes the effect of concentration at
a single edge. For any law and any $\rho\ge0$,
\[
 \E[1-m(X)^2]\le\sup_z\PP(|X-z|\le\rho)
                      +\operatorname{sech}^2(\theta\rho).
\]
Indeed either one sign has zero weight or there is a center $z$ at
which $m(z)=0$. In the latter case the odds identity gives
$1-m(x)^2=\operatorname{sech}^2(\theta(x-z))$. Split at distance
$\rho$ from $z$. In particular one may take $\rho=\theta^{-1/2}$.

Atoms can obstruct uniformity even at $W=1$. On a three-cycle with
independent fair sign couplings the sign product is negative with
probability $1/2$. In that case a ground state must leave exactly
one of the three bonds unsatisfied. Each choice of that bond gives
one energy-minimizing pattern up to reversal. Hence $s_1s_2$ takes both
signs among the ground states. Each sign has Gibbs probability at least
$1/8$ for every $\beta\ge0$, since a most probable configuration has
mass at least $1/8$. Thus $1-\ang{s_1s_2}^2\ge7/16$ on that event, and
the ordered pairs $(1,2)$ and $(2,1)$ alone give $1-\E\ang{q^2}\ge 7/144$.

\head{Other choices of the block size}
The counting argument also applies when $0<\epsilon<\min(1/3,1-\sigma)$,
$0<h<(1-3\epsilon)/(3\sigma)$, $\beta\ge1$ and
$x=(N^\sigma/\beta)^{1/(1-\epsilon)}\ge1$. Use $\lceil N/x\rceil$
children and take $r=Nx^{-h}$. The weight of close pairs is at most
$16(r+x)/N$, allowing for lengths up to $2x$. Since
$\beta N^{-\sigma}=x^{\epsilon-1}$ and $N\ge x^{(1-\epsilon)/\sigma}$,
\[
 \E\ang{\ell_I}\le
 \sqrt{2\big[D(\tau x^\epsilon/4)+4C x^{3\epsilon-1+3\sigma h}
       +16(x^{-h}+x^{1-(1-\epsilon)/\sigma})\big]}.
\]
The three powers are bounded by $x^{-\eta}$ with
$\eta=\min\{1-3\epsilon-3\sigma h,h,(1-\epsilon)/\sigma-1\}>0$.
Thus the bound is $O((\log x)^{-1/4})$ as $x\to\infty$.

\subsection{A remote exterior block}

For a plus exterior the field series converge by square summability.
Fix $\beta>0$, take $u=(1+\sigma)/2$ and skip
$R_L=\lceil L^{u/\sigma}\rceil$ sites to the right of the interval.
Use the next $L$ sites as $B$ and the whole interval as $A$ in
\eqref{eq:replace}. All these spins of $B$ are fixed, so $q_B=1$.
The distances are between $R_L$ and $R_L+2L$. Since $u>\sigma$,
the strength is at least a positive constant times $L^{1-u}$ for
large $L$. The error is $O_\beta(L^{2-3u})$, and $u>3/4$. Thus
$\E\ang{q_-}_{I,+}\to0$. By \eqref{eq:joint}, for each sufficiently
large fixed $\beta$ we have $1-\E\ang{q^2}_{I,+}\le 1/8$ and
$\E\ang{q_-}_{I,+}\le 1/16$ for all large $L$. Since $q\ge q^2-2q_-$,
the spatial average of the expected squared magnetizations is at least
$3/4$. The middle-site selection of Section~\ref{sec:weak}, with arbitrary
middle sites at the finitely many initial lengths, gives a deterministic
nested exhaustion on which \eqref{eq:origin} holds for all sufficiently
large $n$. The same tail argument proves Theorem~\ref{th:finite}. \hfill$\square$

\section{Fixed-exterior subsequential limits}\label{sec:limits}

Use the deterministic intervals of Section~\ref{sec:weak} or
Section~\ref{sec:finite} at a sufficiently large fixed $\beta$. Extend each
plus-exterior law $\mu_n(J)$ to $\spn^\Z$ by its fixed exterior. In both
cases $\E[\mu_n(s_0)^2]\ge1/2$ for all sufficiently large $n$.

\begin{theorem}\label{th:subseq}
For almost every disorder there is a subsequential limit $\mu$ of these
laws that differs from its spin reversal and satisfies the conditional
Gibbs equations with the distance-ordered convention below. If the
disorder is symmetric, its reversal is also a limit of a subsequence
with the same plus exterior. For symmetric disorder, almost surely at
every fixed $i\in\Z$,
\begin{equation}\label{eq:chaos}
     \limsup_n\mu_n(s_i)=-\liminf_n\mu_n(s_i)>0 .
\end{equation}
\end{theorem}

There are two distinct questions. With the plus exterior fixed, which
laws can recur along subsequences? For symmetric disorder we study spin
reversal of the set of limits and show how a discrepancy can be detected
at a specified site. Which limits satisfy the Gibbs equations? For this
we take a joint limit of the disorder and the finite-volume law. We
prove the equations for almost every law sampled from the resulting
conditional distribution. The long-range field needs separate control
since the coefficients
$r^{-\sigma}$ are not absolutely summable.

Newman and Stein \cite[Thm.~3 and p.~977]{NS92} discussed size
dependence for fixed boundary spins at zero temperature in the
short-range Edwards--Anderson model and anticipated similar behavior at
positive temperature. Their invariance result for metastates under
flip-related boundaries \cite[Sec.~IV]{NS98} is related to the symmetry
argument below, which concerns the entire set of subsequential limits.

\subsection{Symmetry of the limit set}

Write $J_{ij}=|i-j|^{-\sigma}X_{ij}$ for the coupling, with
$J_{ji}=J_{ij}$. Let $\Sigma=\spn^{\Z}$ have its product topology and
let $R_0$ denote global spin reversal, acting also on probability laws.
For a finite word $w$ of integers put $s_w=\prod_{i\in w}s_i$, with
multiplicities. We use the coordinates $\mu\mapsto\mu(s_w)$ on the
space of laws on $\Sigma$. These coordinates are continuous and
determine the law, since the indicator of a finite pattern is a product
of factors $(1\pm s_i)/2$. Compactness of $\Sigma$ gives compact
metrizability of the space of laws in the weak topology. Thus the
word coordinates induce that topology, and we may test subsequential
limits by simultaneous visits to a countable basis of open conditions
on finitely many coordinates.

Assume first that the disorder is symmetric. Fix such a basis element
$B$. Let $E$ be the event that $\mu_n\in B$ infinitely often and $E'$
the corresponding event for $R_0\mu_n$. For any cylinder $D$ of the
couplings choose a finite set $U$ containing all sites in the words for
$B$ and both endpoints of every edge defining $D$. Negate every
coupling with exactly one endpoint in $U$. This preserves the disorder
law and fixes $D$. Once $U\subseteq I_n$, flipping all spins in $U$
carries the original finite Gibbs law into the transformed one, with
the same plus exterior. The identity holds on each exterior cutoff and
then almost surely in the limit. On the chosen words the flip acts as
$R_0$. Consequently $\PP(D\cap E)=\PP(D\cap E')$. The two restricted
measures agree on all events by cylinder determination, so $E$ and $E'$
agree almost surely. Applying this simultaneously to the countable
basis shows that the set of subsequential limits is almost surely
invariant under $R_0$. In particular the two extreme values in
\eqref{eq:chaos} are opposite.

\subsection{Transferring a discrepancy to a specified site}

The following argument allows atoms and requires no symmetry.
Let $E$ be any measurable event of positive probability. Outside a
finite set of coordinates, the event $E$ contains a rectangle in any
two distinct unordered edges. More precisely, there are two distinct values at
each of them and a common choice of all other coordinates such that
all four resulting configurations belong to $E$.

To see this, let $d$ be the smaller of $\PP(X<0)$ and $\PP(X>0)$.
It is positive by centering and positive variance. An independent
draw differs from any prescribed value with probability at least $d$.
Choose a finite cylinder $D$ such that
$4\PP(D\mathbin{\triangle}E)<d^2\PP(E)$, using approximation by
the algebra of finite cylinders. At any two coordinates outside its
support draw fresh, independent values. With probability at least
$d^2\PP(E)$ the initial configuration belongs to $E$ and both values
change. The initial configuration, the two separate replacements and
the simultaneous replacement all have the original law. With loss of
probability at most $4\PP(D\mathbin{\triangle}E)$ none lies in the
symmetric difference. The four configurations agree on $D$, so they
all belong to $E$ on the remaining event.

Fix a word $w$. Suppose its plus expectation tends to zero at two
disorders differing only on an edge $uv$, whose values differ by a
nonzero amount. Eventually this is an internal edge. If
$a=\beta(J'_{uv}-J_{uv})$, then
\[
 \mu'_n(s_w)\big(\cosh a+\sinh a\,\mu_n(s_us_v)\big)
 =\cosh a\,\mu_n(s_w)+\sinh a\,\mu_n(s_us_vs_w).
\]
The factor in parentheses is uniformly bounded and $\sinh a\ne0$.
It follows that $\mu_n(s_us_vs_w)\to0$. This comparison is pointwise
at fixed exterior fields. For definiteness take each exterior field
to be the limsup of its two-sided cutoffs, with value zero for a
nonfinite limsup. An internal edge never affects this version.

For any two distinct sites $u,v$, apply the rectangle assertion to the
event that $\mu_n(s_w)\to0$ but $\mu_n(s_us_vs_w)$ fails to tend to
zero. If this event has positive probability, take a fresh site $r$
large enough that the edges $ur,vr$ avoid the finite exceptional set.
Use the two-value comparison along the $vr$ direction in both rows
and then along the $ur$ direction. At the initial corner we obtain
$\mu_n(s_us_rs_vs_rs_w)\to0$, contradicting $s_r^2=1$. The implication
also holds for $u=v$ and hence holds almost surely for all site pairs
and words at once.

Vanishing of the mean at any one site would now imply vanishing at
every site, and then on every odd word by adjoining pairs. Even words
agree under reversal. This would give agreement of the two exteriors
on every fixed local test, contrary to Section~\ref{sec:weak} and its
finite-variance extension. We have proved, almost surely,
\[
    \limsup_n|\mu_n(s_i)|>0\qquad\text{for all }i\in\Z.
\]
Once $i\in I_n$, $\mu_n(s_i)$ equals the difference of the two exterior
probabilities of the fixed cylinder $\{s_i=1\}$. Under symmetric
disorder the preceding subsection gives \eqref{eq:chaos}.

\head{An anti-concentration bound}
For comparison, restoring $k$ edges at once introduces products of
$t_e=\tanh(\beta J_e)$, since each edge contributes a factor proportional
to $1+t_e s_i s_j$. A multiaffine polynomial of these inputs with
nonzero coefficient of the full monomial is nonzero with probability
at least $(1-p_*)^k$, where $p_*=\sup_x\PP(X=x)<1$. Indeed the variables
are independent and each transformation is injective. For $k=0$ the
claim is immediate. For $k>0$ the slope in the last variable has
nonzero full coefficient in the other variables. Induction gives
probability at least $(1-p_*)^{k-1}$ of a nonzero slope. In that case
at most one value of the last variable can give a zero.

\subsection{A conditional distribution on actual limits}

We adapt the joint-limit construction of Aizenman and Wehr
\cite[Prop.~5.1 and Appendix~I]{AW} to our sequence of intervals with
plus exterior. We use covariance under finite resampling and do not
require translation covariance.

Let $\mathcal M$ be the space of probability laws on $\Sigma$. The
disorder space is a countable product of real lines with fixed marginal
$\PP$, and $\mathcal M$ is compact. Thus the joint laws of
$(J,\mu_n(J))$ are tight. Choose a deterministic subsequence giving
a weak limit and disintegrate it as
\[
     \rho(\dd J,\dd\mu)=\PP(\dd J)\,\kappa_J(\dd\mu).
\]
At fixed disorder $J$, $\kappa_J$ describes the distribution of the
random spin law $\mu$ in this joint limit. For \emph{any} such subsequence
we prove the following. Almost surely
every point of the support of $\kappa_J$ is reached along a further
subsequence at that same $J$. The conditional Gibbs equations hold
$\kappa_J$-almost surely. If $\mathcal A=\{\mu:R_0\mu\ne\mu\}$, then
$\kappa_J(\mathcal A)$ is almost surely a constant $a\ge1/2$.
For symmetric disorder $\kappa_J$ itself is almost surely invariant
under spin reversal.

\head{Support}
Here is a useful observation for any sequence of measurable maps
$J\mapsto z_n(J)$ into a compact metric space. A joint weak limit
with fixed first marginal gives full mass to pairs $(J,z)$ for which
$z$ is a cluster point at $J$ along the chosen subsequence. Indeed, for
a basic open set $U$ and integer $N$, let $D$ consist of the $J$ for
which all selected terms after $N$ miss $U$. Cover $D$ by an open
$O$ with $\PP(O\setminus D)$ arbitrarily small. The joint mass of
$O\times U$ is eventually at most $\PP(O\setminus D)$. The open-set
inequality passes this bound to the limit. Thus $D\times U$ has zero
limiting mass. Use a countable base and all $N$. Applied to $\mu_n$,
this proves the support assertion since the cluster set is closed.

\head{Resampling}
Independently draw a second array $\widetilde J$ and exchange the two
arrays on a finite set $F$ of edges, writing the results as
$J',\widetilde J'$. Once all endpoints are internal, the new law is
$T_{J,J'}\mu_n(J)$ where
\[
 T_{J,J'}\mu(\dd s)\ \propto\
    \exp\!\left(\beta\sum_{ij\in F}(J'_{ij}-J_{ij})s_i s_j\right)
       \mu(\dd s).
\]
This map is jointly continuous by the finite number of affected spin
patterns and positivity of the denominator. Its inverse exchanges
$J,J'$ and it commutes with $R_0$. Exchange preserves the two-copy
product law. Consequently the triples
\[
 (J,\widetilde J,T_{J,J'}\mu_n(J)),\qquad
 (J',\widetilde J',\mu_n(J))
\]
have the same law for all sufficiently large $n$. The two continuous
maps of $((J,\mu_n(J)),\widetilde J)$ preserve this identity in the
joint limit. Conditioning on the first two coordinates and using
uniqueness of disintegration gives
\[
           \kappa_{J'}=(T_{J,J'})_*\kappa_J
                       \qquad\text{almost surely}.
\]
This holds simultaneously for every finite $F$. In particular
$a(J)=\kappa_J(\mathcal A)$ is unchanged. For any cylinder $D$ depending
on $F$, exchange gives
$\E[\one_D(J)a(J)]=\E[\one_D(\widetilde J)a(J)]=\PP(D)\E a(J)$.
Cylinder determination gives constancy, and continuity of the squared
spin mean yields
\[
 a\ \ge\ \E\int\mu(s_0)^2\,\kappa_J(\dd\mu)\ \ge\ 1/2 .
\]
The first inequality holds because this square vanishes on the
reversal-invariant laws and is at most one.

For symmetric disorder, test the joint law by a bounded continuous
function of finitely many couplings and word expectations. The flip
in Section~\ref{sec:limits}.1 fixes those couplings and reverses those
word expectations for all sufficiently large $n$. The limiting joint
law therefore agrees with its image under $(J,\mu)\mapsto(J,R_0\mu)$
on all finite projections, hence everywhere. Uniqueness of
disintegration proves the asserted symmetry of $\kappa_J$.

\head{Control of the field tails}
For a site $i$, radius $r$ and tolerance $\epsilon>0$ write
\[
 B(i,r,\epsilon)=\left\{s:
   \sup_{m>r}\left|\sum_{r<|j-i|\le m}\beta J_{ij}s_j\right|>\epsilon
                      \right\}.
\]
The next subsection proves that $\E\mu_n(B(i,r,\epsilon))$ tends to
zero as $r\to\infty$ uniformly over $n$ with $i\in I_n$. We need
control at the very same disorder along a subsequence realizing a
typical limit. To obtain it, mark the good volumes as follows.

Write $e_t=1/(t+1)$ for $t\ge1$. For each integer $k\ge1$ choose
positive $a_{it}$ with $\sum_{i,t}a_{it}\le1/(k+1)$, then deterministic
radii $r_{kit}\ge t$ with $\E\mu_n(B(i,r_{kit},e_t))\le e_t a_{it}$
whenever $i\in I_n$. The $k$th mark of volume $n$ is one if
\[
        \mu_n(B(i,r_{kit},e_t))\le e_t
                  \quad(i\in I_n,\ t\ge1)
\]
and zero otherwise. Markov's inequality and the union bound give
probability at most $1/(k+1)$ for a zero mark.

Adjoin this countable binary sequence to $\mu_n$ and take a further
joint weak limit. The mark space is compact and each coordinate
event is clopen, so the limiting marks satisfy the same bounds.
Almost surely at least one mark is one. The support argument applies to
these augmented maps. Thus for almost every $(J,\mu)$ under $\rho$ we
can realize $\mu$ at $J$ along a further subsequence on which some
fixed mark $k$ is eventually one. For each $i$, each $\epsilon,\delta>0$
and arbitrarily large $r$, we have along this subsequence
\[
   \mu_n(B(i,r,\epsilon))\le\delta \quad\text{eventually}.
\]
Indeed take $r=r_{kit}$ with $t$ large enough that
$e_t\le\min(\epsilon,\delta)$. This is the tail control used below.

\subsection{Convergence of the long-range fields}

Read \cite[Appendix~A.4, Thm.~1 and Prop.~3]{Read22} proved the
Gibbs property at positive temperature for metastate samples in a
class of mixed $p$-spin systems with translation-invariant disorder,
using a suitable cofinal sequence of cutoffs. We control the maximum over all
larger radii and retain a tail bound along subsequences realizing a
sample at the same disorder. For the single-bond bound and comparison
after deleting bonds, see also \cite[(3.44)--(3.47), (A18)--(A25)]{Read22}.

Put $H_{ij}=\beta J_{ij}$, $v_{ij}=\E H_{ij}^2$,
$V_r=\sum_{|j-i|>r}v_{ij}$ and
$Y_{r,m}=\sum_{r<|j-i|\le m}H_{ij}s_j$. For $i\in I_n$ we have
\begin{equation}\label{eq:tail}
 \E\mu_n\!\left(\sup_{m>r}|Y_{r,m}|>\epsilon\right)
     \le V_r/\epsilon^2+\sqrt{V_r/2}.
\end{equation}
To prove this, first restrict $m$ to $r<m\le r+M$. Delete only the
bonds incident to $i$ in that band. The resulting law $P$ is independent
of the deleted couplings. Indeed one may set their coordinates to zero
in the finite cutoffs of the log weights and take the limit. The
difference from the original log weight is eventually the finite sum
$T=s_iY_{r,r+M}$, with exterior spins fixed at $+1$. Thus the original
law $Q=\mu_n$ is the tilt of $P$ by $e^T$.

For each fixed spin configuration under $P$ the band gives independent
centered increments with total variance at most $V_r$. Stop at the first
radius where the absolute partial sum exceeds $\epsilon$, or at the end
if there is no such radius. Both terms at the same radius are included
together. For each off-diagonal term in the stopped second moment,
integrate out a coupling of maximal radius in the pair, fixing all
others. Inclusion of that radius depends only on smaller radii, so
this integral is zero. The diagonal terms cost at most $V_r$.
For the indicator $f$ of a crossing, this gives $\E P(f)\le V_r/\epsilon^2$.

To compare the two probabilities let $P_s,Q_s$ be the masses at $s$,
$R_s=T(s)-\log P(e^T)$ and $\Delta_s=Q_s-P_s$. For every $a>0$,
\[
 2a|\Delta_s|\le a^2(Q_s+P_s)+\Delta_s R_s .
\]
Indeed if $Q_s\ge P_s$ then $\Delta_s\le Q_s R_s$ by
$P_s=Q_s e^{-R_s}$, and completing the square gives the bound.
Interchange $P_s,Q_s$ and negate $R_s$ for the other case.
Using $|2f-1|\le1$ and summing gives
\[
 4a\big(Q(f)-P(f)\big)\le 2a^2+Q(T)-P(T).
\]
The event may depend on the band variables. We have $\E P(T)=0$.
For each restored edge write $m(h)=Q(s_i s_j)$ as a function of
$h=H_{ij}$ at fixed other couplings. Differentiation gives
$m'=1-m^2$, so $\E[H_{ij}(m(H_{ij})-m(0))]\le v_{ij}$.
Centering removes $m(0)$, whence $\E Q(T)\le V_r$. Take
$a=\sqrt{V_r/2}$ and send $M\to\infty$ by bounded convergence.
This proves \eqref{eq:tail}.

The same bound holds after replacing the left side of
\eqref{eq:tail} by $\int\mu(B(i,r,\epsilon))\,\rho(\dd J,\dd\mu)$.
Indeed the event is open in $(J,s)$, being a union of strict finite-sum
inequalities. The map $(J,\mu)\mapsto\delta_J\otimes\mu$ is weakly
continuous. Approximate the open indicator from below by bounded
continuous functions, pass to the joint limit at fixed approximation,
then use monotone convergence.

For almost every pair $(J,\mu)$ use the realizing subsequence above.
At fixed $J$ the event $B(i,r,\epsilon)$ is open in the spin space.
The subsequence bound therefore gives
$\mu(B(i,r,\epsilon))\le\delta$ at the chosen radii. Failure of the
Cauchy criterion with oscillations exceeding $2\epsilon$ arbitrarily
far out implies membership in every such event. Let $\delta$ decrease
to zero and use countably many tolerances and sites. The fields
$h_i(s)=\sum_{j\ne i}H_{ij}s_j$ converge in distance order
$\mu$-almost surely at every site.

\subsection{Passing the conditional equations to the limit}

Let $\tau_i$ flip only spin $i$ and set $c_i(s)=(1+e^{2s_i h_i(s)})^{-1}$.
Use the limsup of the distance cutoffs, again setting nonfinite
values to zero.
For a spin configuration extended by the positive exterior, $h_i$
agrees almost surely with the internal sum plus the exterior field
multiplied by $\beta$. For a fixed interval, changing equal cutoffs
on the two exterior rays to a common distance cutoff shifts each
endpoint by a fixed number of terms. These terms tend to zero almost
surely by summability of their second moments. Thus for all $n$
with $i\in I_n$ the direct ratio of the two spin weights gives
\[
 \mu_n(f c_i)=\mu_n\big((f\circ\tau_i)c_i\big)
\]
for all continuous $f$. The rate truncated at radius $r$ is continuous.
Outside $B(i,r,\epsilon)$ the limsup is within $\epsilon$ of the
truncated field, so the rate differs from $c_i$ by at most $2\epsilon$
by the Lipschitz bound for the logistic function. Choose the radius
above with $\delta=\epsilon$. The error on either side after truncation
is at most $3\epsilon\|f\|_\infty$, eventually along the subsequence
and also for $\mu$. Pass to the weak limit with fixed truncation
and then let $\epsilon$ tend to zero.

\head{From one site to a finite region}
The limiting identity says that the finite measure $c_i\mu$ is invariant
under $\tau_i$, since continuous tests determine measures on the compact
spin space.

For finite $\Lambda$ let $K_u(s)$ be the normalized weight
\[
  K_u(s)\ \propto\
   \exp\left(\sum_{\substack{i,j\in\Lambda\\ i<j}}H_{ij}u_i u_j
      +\sum_{i\in\Lambda}u_i\sum_{j\notin\Lambda}H_{ij}s_j\right),
       \qquad u\in\spn^\Lambda .
\]
Sum in increasing distance, using a measurable function of the exterior
on the exceptional set of divergence. Each $K_u$ is strictly positive.
Beyond the diameter the exterior truncation equals the full truncation
minus the internal field. Thus on the set of convergence, for
$w=s_\Lambda$ and $i\in\Lambda$,
\[
   \frac{K_{\tau_i w}(s)}{K_w(s)}
      =e^{-2s_i h_i(s)}=\frac{c_i(s)}{c_i(\tau_i s)} .
\]

Let $g$ be any nonnegative exterior measurable test. Integrate
$\one_{\{s_\Lambda=w\}}g(s)/(K_w(s)c_i(s))$ against the invariant
measure $c_i\mu$. The ratio identity shows that
$\int_{\{s_\Lambda=w\}} g/K_w\,\dd\mu$ is unchanged by a one-bit
change of $w$, hence is the same for every pattern. For two patterns
$u,v$, apply this equality to $g K_u K_v$ to get
\[
  \int_{\{s_\Lambda=u\}}g K_v\,\dd\mu
      =\int_{\{s_\Lambda=v\}}g K_u\,\dd\mu .
\]
The intermediate integrals are allowed to be infinite. After cancellation
both sides are finite for integrable $g$, and the equality extends to
signed integrable tests. Summing over $v$ gives
$\mu(g\one_{\{s_\Lambda=u\}})=\mu(g K_u)$, the conditional Gibbs
equations. On the full-measure set of field convergence, spin reversal
negates the fields and preserves the rates. It commutes with each
flip and therefore preserves these equations.

Thus, for almost every $J$, the conditional law $\kappa_J$ gives full
mass to actual limits satisfying all these equations. Since it gives
mass at least $1/2$ to asymmetric states, we may choose such a limit
with $\mu\ne R_0\mu$. For symmetric disorder the first part of this
section puts its reversal in the limit set for the same plus exterior.
This completes
Theorem~\ref{th:subseq}. \hfill$\square$

For the local-field convention compare \cite[Sec.~2]{GNS}
and \cite[Sec.~II.B]{Read}. At fixed $i$ a cutoff about the origin
and one about $i$ differ by at most $2|i|$ terms, which vanish almost
surely since $\sum_j J_{ij}^2<\infty$.
We make no assertion of purity, of a particular
empirical frequency or of the Gibbs property of every subsequential
limit. The oscillation assertion uses the selected intervals.

\subsection{One-site means in the conditional distribution}

\begin{corollary}[Site means of asymmetric states]\label{cor:sites}
Fix any joint limit from Section~\ref{sec:limits}.3. For almost every
$J$, for $\kappa_J$-almost every $\mu$, simultaneously at all sites,
\[
         \mu(s_i)\ne0\quad\Longleftrightarrow\quad R_0\mu\ne\mu .
\]
On the same full-measure set of disorders,
$\kappa_J\{\mu:\mu(s_i)\ne0\}=a\ge1/2$ for every $i$.
For symmetric disorder, $\kappa_J\{\mu:\mu(s_i)>0\}$ and
$\kappa_J\{\mu:\mu(s_i)<0\}$ both equal $a/2$.
\end{corollary}

\begin{proof}
Sample $(J,\mu)$ from $\rho$ together with an independent copy of the
disorder. Write $\mathbb Q=\rho\otimes\PP$ for this law.
Fix distinct sites $u,v$ and a word $w$. We show that the event
\[
   E=\{\mu(s_w)=0,\ \mu(s_us_vs_w)\ne0\}
\]
has probability zero. Take $r>\max(u,v)$ and use the fresh couplings
to resample the edges $ur,vr$ separately and together. Write $\mu'_r$
for any one of the three reweighted states. By the exchange identity
in Section~\ref{sec:limits}.3 it has the same marginal law as $\mu$.

As $r\to\infty$, both changes of interaction tend to zero almost surely,
by summability of their second moments. The reweighting factors converge
uniformly in the spin configuration to one. Thus $Y_r=\mu'_r(s_w)$
tends to $Y=\mu(s_w)$ almost surely. Equality of the marginal laws gives
\[
     \mathbb Q(Y=0,\ Y_r\ne0)=\mathbb Q(Y\ne0,\ Y_r=0)\longrightarrow0,
\]
by bounded convergence on the right. This argument works even when the
law of $Y$ has an atom at zero.

If $E$ had positive probability, its intersection with the event that
both fresh values differ from the old ones would have probability at
least $d^2\rho(E)>0$ with $d$ from Section~\ref{sec:limits}.2. For large
$r$ the sum of the three probabilities of losing a zero is below this
bound. We can thus find a realization in the intersection at which the
word mean is zero at all four corners. The one-edge formula of
Section~\ref{sec:limits}.2 applies to each reweighted probability law.
Comparing along $vr$ in both rows gives zero mean for $s_vs_rs_w$ at
both starting corners. Comparing these along $ur$ gives zero mean for
$s_us_rs_vs_rs_w=s_us_vs_w$, a contradiction.

Take the common full-measure event for the countably many words and
pairs. A zero mean at a single site forces all odd word means to vanish,
as in Section~\ref{sec:limits}.2. The word coordinates then give
$R_0\mu=\mu$. The converse follows by reversal. Disintegrate this
almost sure assertion and use invariance of $\kappa_J$ under reversal
in the symmetric case to split the nonzero mass equally.
\end{proof}

\section{Scope of the results}\label{sec:scope}
In the zero-field Gaussian model, the overlap bounds separate high and
low temperatures without assuming monotonicity. For the boundary test,
the low-temperature bound \eqref{eq:origin} contrasts with the
high-temperature mean-square decay in \cite[Thm.~1 and Prop.~2.1]{FZ}.
We do not locate a critical
temperature, address $\sigma=1$ or classify low-temperature states.
The splitting in \eqref{eq:cross} uses independent interactions between
\emph{every} pair of sites in two blocks. Nearest-neighbor edges across
faces of three-dimensional boxes do not supply this field for the volume
overlaps. The present results leave that model open.

\appendix
\section{A power law at a fixed threshold}\label{app:rate}

For the notation of Theorem~\ref{th:positivity}, any $0<\alpha\le1$ and
$v\ge1$, we have
\begin{equation}\label{eq:fixed}
 \E\,\nu_{vG}^{\otimes2}\{u\cdot w\le-\alpha\}
                   \le 20 v^{-\alpha^2/1920}.
\end{equation}
The exponent degenerates as the threshold falls. This bound is useful
for individual tail probabilities. Its direct integral is weaker for the
first moment than \eqref{eq:positive}.

\begin{proof}
First suppose that the prior has finite support. For a deterministic
field $x$, put
\[
 P(x)=\int \exp\{-v(q+\alpha)_+\}\,
             \nu_{vx}(du)\nu_{vx}(dw),\qquad
 g(x)=-\frac{\log P(x)}{4v},\qquad q=u\cdot w .
\]
The integrand majorizes $\one_{\{q\le-\alpha\}}$ and lies in
$[e^{-2v},1]$. Thus $0\le g\le1$. Differentiating the two log
partition functions shows that $d(x)=\nabla g(x)$ is one quarter of
the difference of two means of $u+w$, under the original tilted
product and under its reweighting by the integrand. In particular
$\|d(x)\|\le1$.

Let $X,G$ be independent standard Gaussian vectors. For $0\le r<1$
write $s=\sqrt{1-r^2}$, $Y=rX+sG$ and
\[
 Z(r,X)=\frac{\E_G g(Y)}s,\qquad c=\frac{\alpha^2}{192}.
\]
Here $\E_G$ holds $X$ fixed. Set $\lambda=vs$ and
$b=\alpha\lambda/24$. Since $0\le b\le v$,
$\exp\{-v(q+\alpha)_+\}\le e^{-b\alpha}e^{-bq}$.
Absorb the field $vrX$ into the prior and apply
Lemma~\ref{lem:pair} to the independent field $\lambda G$. This gives
\[
 4vs Z(r,X)=-\E_G\log P(Y)
 \ge b\alpha-\frac{12b^2}{\lambda}
 =\frac{\alpha^2\lambda}{48},
 \qquad Z(r,X)\ge c .
\]

Use the rational function
\[
 f(z)=\frac{3z+18}{z^2+6z+18},\qquad H(r)=\E f(Z(r,X)).
\]
For $0<r<1$ write $Z=Z(r,X)$ and $D=\E_G d(Y)$. Direct
differentiation gives
\[
 \nabla_X Z=\frac r s D,\qquad
 \partial_r Z=\frac{rZ}{s^2}+
       \frac{1}{s^3}\E_G[d(Y)\cdot(X-rY)] .
\]
These differentiations, including that of $H$, are valid under the
integral. On compact subintervals of $[0,1)$, the factors $1/s$ are
bounded, $g$ and $d$ are bounded, and the velocity of $Y$ is bounded by
a constant times $\|X\|+\|G\|$. In particular $H$ is continuous at zero.
Conditionally on $Y$, the vector $X$ is Gaussian with mean $rY$ and
covariance $s^2 I$. Integrating by parts in $X$ at fixed $Y$ gives
\[
 \E[f'(Z)d(Y)\cdot(X-rY)]
 =rs\,\E[f''(Z)d(Y)\cdot D].
\]
It follows that
\[
 H'(r)=\frac r{s^2}\E\big[Z f'(Z)+f''(Z)d(Y)\cdot D\big].
\]
For $z\ge0$ the function $f$ satisfies $3/(z+3)\le f(z)\le1$.
Writing $h=z^2+6z+18$, we have
\[
 f'(z)=-\frac{3(z^2+12z+18)}{h^2},\qquad
 f''(z)=\frac{6z(z^2+18z+54)}{h^3}.
\]
Thus $0\le3 f''(z)\le-zf'(z)$ and $-(z+6)f'(z)\ge f(z)$.
For $z\ge c$, since $0<c\le1/2$,
\[
 zf'(z)+f''(z)\le-\frac{2z}{3(z+6)}f(z)\le-\frac c{10}f(z).
\]
As $d(Y)\cdot D\le1$, the function $H(r)s^{-c/10}$ is nonincreasing.
Consequently $H(r)\le s^{c/10}$.

Choose $r$ so that $s=1/v$. With $X$ fixed, the function
$L(G)=4v g(Y)$ has mean $4Z$ and gradient of norm at most $4$.
Hence $\E_G|L-4Z|\le8$. Indeed, compare $L(G)$ with $L(G')$ for an
independent copy $G'$ and integrate along the quarter rotation
$G\cos t+G'\sin t$. Its velocity is an independent standard Gaussian
at each $t$, so the expected absolute derivative is at most $4$ by
Cauchy--Schwarz. The bound follows from Jensen and $4\pi/2\le8$.
For $Z\ge1$ we have
\[
 e^{-L}\le\frac{1+|L-4Z|}{Z}
\]
by splitting at $L=Z$. Thus $\E_G P(Y)\le9/Z\le20 f(Z)$.
For $Z\le1$ the same final bound follows from $P\le1$.
Averaging in $X$ and using that $Y$ is standard Gaussian yields
$\E P(Y)\le20 v^{-\alpha^2/1920}$.

For an arbitrary prior, approximate the spin by simple maps taking
values in the closed unit ball and converging almost surely. The
integrand defining $P$ is continuous in the two spins. At each fixed
field the numerator and denominator converge by bounded convergence,
and the limiting denominator is positive. Another application of
bounded convergence, now using $0\le P\le1$, gives the same bound
for the general prior. The initial majorization includes equality
at the threshold.
\end{proof}

\section{A limitation of arbitrary prior weights}\label{app:code}

At fixed sufficiently large $\beta$, allowing general independent priors in
Theorem~\ref{th:order} precludes a uniform assertion that
$\PP(|q|<1/2)\to0$ as $L\to\infty$. Here is a construction for either
metric. It leaves the question for the constant prior untouched.

We construct one family of codes for both metrics and every $\sigma>1/2$.
Let $L\ge128$, $M=\lfloor e^{L/100}\rfloor$ and $m=\lfloor L/128\rfloor$.
We use both the uniform prior on $M$ words and the uniform prior on
those words together with their global reversals.

\head{Two separations}
For $b\in\spn^{V_L}$ set $T(b)=(b_1,b_1b_2,\ldots,b_{L-1}b_L)$.
This is a permutation of the cube, since the first spin and the
successive products determine every spin. Choose patterns $b^1,\ldots,b^M$
such that for $i\ne j$ both
\[
 |b^i\cdot b^j|<L/4,\qquad |T(b^i)\cdot T(b^j)|<L/4 .
\]
Indeed for a uniform pattern $B$ and fixed $b$, the bound
$\cosh t\le e^{t^2/2}$ at $t=\pm1/4$ gives
$\PP(|b\cdot B|\ge L/4)\le2e^{-L/32}$. The same bound holds after
applying $T$. We can choose the patterns successively since
$4M e^{-L/32}<1$.

Since $2^m\le M$, label the patterns by a surjection
$x:\{1,\ldots,M\}\to\spn^m$ and fix a right inverse before sampling.
Form $s^i$ by replacing sites $2r-1,2r$ of $b^i$ by $1,x_r(i)$ for
$1\le r\le m$. At most $2m$ entries change in the original pattern
and at most $2m+1$ entries in its path transform. The two inner
products thus change by at most $4m+2$. Their absolute values are
now less than $L/3$. In particular different indices give $|q|<1/2$
with either choice of signs, so all $2M$ signed words are distinct.
Two representatives differ in more than $L/3-1\ge(L-1)/4$ path
products, allowing for the first entry of the transform.

\head{Energy and entropy}
Write $X_s=\sum_{i<j}d(i,j)^{-\sigma}g_{ij}s_i s_j$ and
$a=\E|g_{12}|$. The path edges alone give
$\E(X_{s^i}-X_{s^j})^2\ge L-1$ for distinct indices. To bound the
maximum directly, use the fixed right inverse to choose the word
with labels given by the signs of $g_{2r-1,2r}$, choosing $+1$ at zero.
These $m$ bonds have
length one and all other couplings are independent of the chosen word.
Thus $\E\max_i X_{s^i}\ge ma\ge aL/256$.

Reversal leaves every energy unchanged. The two priors give the
same Gibbs probabilities on indices since doubling multiplies both
numerator and denominator by two. The entropy of the index is at
most $\log M$, so
\[
  \E\ang{X_s}\ge \E\max_i X_{s^i}-(\log M)/\beta\ge aL/512
  \qquad(\beta\ge512/a).
\]
Gaussian integration by parts yields
\[
  \E\ang{X_s}
    =\beta\sum_{i<j}d(i,j)^{-2\sigma}\E\ang{1-s_i s_j t_i t_j}
    \le 2\beta L C_\sigma\,\PP(|q|<1/2),
\]
where $C_\sigma=2(1+\sum_{r\ge1}r^{-2\sigma})$. Indeed each summand
inside the brackets vanishes when the indices agree, and there are at
most two sites at each positive distance from a given site. Thus the
probability is at least $a/(1024 C_\sigma\beta)$ for every $L\ge128$.

\end{document}